\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp moments of consecutive divisor gaps at a prescribed divisor count},
 pdfauthor={David LaPierre},pdfsubject={Multiplicative number theory},
 pdfkeywords={consecutive divisors, divisor function, extremal problems, prime factors}}
\makeatletter
\def\ps@articlehead{%
 \def\@oddhead{\small\itshape Sharp moments of consecutive divisor gaps\hfil
 \normalfont\small David LaPierre}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\small\thepage\hfil}%
 \let\@evenfoot\@oddfoot}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\D}{\mathcal D}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\dist}{dist}
\title{\vspace{-1.6em}Sharp moments of consecutive divisor gaps\\at a prescribed divisor count}
\author{David LaPierre\\[-1pt]
\small ORCID \href{https://orcid.org/0009-0008-7307-922X}{0009-0008-7307-922X}}
\date{22 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $E_p(n)$ be the sum of $(d'/d-1)^p$ over consecutive positive
divisors $d<d'$ of $n$. For $p>1$ and $c>0$, the least possible
limiting value of $E_p(n)$ subject to
$\tau(n)\sim c(\log n)^{p/(p-1)}$ is $2\zeta(p)+c^{1-p}$.
In particular, bounded $E_2$ is possible with only a constant times
$(\log n)^2$ divisors, answering a question of Erd\H{o}s.
We construct examples in every sufficiently large interval
$[x-x^{0.77},x]$. The same construction minimizes all fixed moments
asymptotically over a range of prescribed divisor counts. For sequences
attaining the critical limit, the possible limits of the logarithm
of the largest prime factor divided by $\log n$ are precisely
$0,1/2,1/3,\ldots$. At the opposite extreme, write $D(x)$ for
the maximum divisor count up to $x$. If $n\le x$ and
$D(x)/\tau(n)=o(\log\log x)$, then $E_p(n)\to 2\zeta(p)$. At the
boundary of order $\log\log x$, the least positive integer failing
to divide $n$ determines the moment up to $o(1)$.
\end{abstract}

\section{The divisor count and the cost of the gaps}

Write $1=d_1<\cdots<d_T=n$ for the positive divisors of an integer
$n>1$. Put $T=\tau(n)$, $L=\log n$ and
\[
 E_p(n)=\sum_{i=1}^{T-1}\left(\frac{d_{i+1}}{d_i}-1\right)^p
 \qquad(p>1).
\]
Logarithms are natural unless the base is indicated.
Since the logarithmic gaps sum to $L$, H\"older's inequality gives
$E_p(n)\ge L^p/(T-1)^{p-1}$. In particular, if $E_2(n)$ stays bounded
as $n$ tends to infinity, then $T\gg L^2$.

Erd\H{o}s asked whether this quadratic lower bound could be attained
up to a constant factor \cite[p.~5, after (3)]{E83}. He expected
$T/L^2$ to tend to infinity \cite[p.~68, after (29)]{EA}.
In \cite[pp.~68--69, (5)--(7)]{EJ} this divergence is stated in (6),
and (7) asks for examples below $g(n)L^2$ for every prescribed
$g(n)\to\infty$. Boundedness of the moments along a sequence was
established by Vose \cite{Vose}. Tenenbaum
\cite[pp.~2--3, Theorem~1]{Ten} used the same H\"older argument and
studied factorials, least common multiples of initial segments and
primorials. See also the correction \cite{Corr}.

\begin{theorem}\label{th:sharp}
For each $p>1$, as $n\to\infty$ through all integers,
\begin{equation}\label{eq:lower}
 E_p(n)\ge 2\zeta(p)+(1-o(1))\frac{L^p}{T^{p-1}}.
\end{equation}
For each $p>1$ and $c>0$, one can choose an integer
$n=n(x)\in[x-x^{0.77},x]$ for every sufficiently large real $x$ so that
\begin{equation}\label{eq:critical}
 T\sim cL^{p/(p-1)},\qquad E_p(n)\longrightarrow 2\zeta(p)+c^{1-p}.
\end{equation}
\end{theorem}

For $p=2$ the sharp limit at count $cL^2$ is $\pi^2/3+1/c$.
Thus (6) of \cite{EJ} fails as printed, and (7) holds even with
a fixed positive multiplier. Equivalently, for $D>2\zeta(p)$,
\[
 \liminf_{\substack{n\to\infty\\ E_p(n)\le D}}
 \frac{\tau(n)}{(\log n)^{p/(p-1)}}
 =(D-2\zeta(p))^{-1/(p-1)}.
\]
Indeed, \eqref{eq:lower} gives the lower bound, and
\eqref{eq:critical} applies with any $c$ strictly larger than the
right side. For $D\le 2\zeta(p)$ there are only finitely many solutions
to $E_p(n)\le D$.

The construction gives a simultaneous assertion. Throughout, a
prescribed divisor count is an asymptotic condition except where
an exact count is specified.

\begin{theorem}\label{th:sim}
Put $X=\log x$. Let $Y=Y(x)>0$ satisfy $Y/X\to\infty$ and
$\log Y=o(\sqrt X)$. For every sufficiently large real $x$ one can
choose $n=n(x)\in[x-x^{0.77},x]$ with $\tau(n)\sim Y$ such that
\begin{equation}\label{eq:sim}
 E_p(n)=(1+o(1))\left(2\zeta(p)+\frac{X^p}{Y^{p-1}}\right)
\end{equation}
simultaneously for all fixed $p>1$, uniformly on compact subintervals
of $(1,\infty)$.
\end{theorem}

The relative error in \eqref{eq:sim} applies to the entire expression.
When $X^p/Y^{p-1}\to0$, the formula gives convergence to $2\zeta(p)$.
Choosing $Y=cX^{p/(p-1)}$ gives \eqref{eq:critical}.
Sections~\ref{sec:cost} and~\ref{sec:prime} treat other convex gap
costs and the prime factors of sequences satisfying \eqref{eq:critical}.
Appendix~\ref{sec:dense} extends \eqref{eq:sim} to the full range
$Y\le\max_{v\le x}\tau(v)$ with $Y/X\to\infty$, at the cost of
weakening the location bound to $x-n\ll x X^{-0.475}$.

\section{The two ends and the middle}

\subsection{The lower bound}
We have $\log T=o(L)$. In fact, for every fixed $\eps>0$ and prime
$\ell\ge2^{1/\eps}$, one has $a+1\le2^a\le\ell^{\eps a}$ for
$a\ge0$. Each smaller prime costs a bounded factor, since
$(a+1)\ell^{-\eps a}$ is bounded. Multiplication gives
$T\ll_\eps n^\eps$.

Insert into the divisor list all integers $j\le T$ and all points
$n/j$ for $1\le j\le T$, discarding repetitions. The two inserted
sets are disjoint for large $n$. A split of a logarithmic gap
$u+v$ cannot increase the sum, since for $u,v\ge0$,
\[
 (e^{u+v}-1)^p\ge ((e^u-1)+(e^v-1))^p
 \ge(e^u-1)^p+(e^v-1)^p.
\]
The points up to $T$ are precisely the integers there. Reflection
$d\mapsto n/d$ gives identical costs at the other end.
All points strictly between $T$ and $n/T$ were original divisors
other than $1,n$. Thus there are at most $T-1$ middle gaps, of total
logarithmic length $L-2\log T$. Applying H\"older's inequality to
these gaps gives
\begin{equation}\label{eq:refine}
 E_p(n)\ge 2\sum_{j<T}j^{-p}
       +\frac{(L-2\log T)^p}{(T-1)^{p-1}}.
\end{equation}
The tail $\sum_{j\ge T}j^{-p}\ll_p T^{1-p}$ is negligible compared
with $L^p/T^{p-1}$, even if $T$ stays bounded. This proves
\eqref{eq:lower} uniformly on compact exponent intervals.

\subsection{A distance integral}
For a positive integer $N$ write
\[
 \D(N)=\{\log d:d\mid N\},\qquad D_N(u)=\dist(u,\D(N)).
\]
Put $\Phi_p(t)=p e^{2t}(e^{2t}-1)^{p-1}$ for $t\ge0$. If
$a,b\in\D(N)$ and $a\le b$, then
\begin{equation}\label{eq:kernel}
 \sum_{a\le v<v'\le b}(e^{v'-v}-1)^p
   =\int_a^b \Phi_p(D_N(u))\,du,
\end{equation}
where the sum runs over consecutive points of $\D(N)$. Indeed, the
integral on a gap of length $g$ is $2\int_0^{g/2}\Phi_p(t)\,dt
=(e^g-1)^p$. The function $\Phi_p$ is increasing and
\begin{equation}\label{eq:small}
 \Phi_p(t)=p\,2^{p-1}t^{p-1}(1+O(t))\qquad(t\downarrow0),
\end{equation}
uniformly on compact exponent intervals. The integral allows us to
bound different parts of a gap using different sets of divisors.

\subsection{Plan of the construction}
Fix $1<p_0\le p_1<\infty$. We first prove Theorem~\ref{th:sim}
for $p\in[p_0,p_1]$. If the logarithms of the divisors were evenly
spaced in the middle, their spacing would be about $X/Y$ and their
cost would be about $X(X/Y)^{p-1}$. The first few divisors at either
end have much larger gaps. We arrange for these ends to consist of
integers and their reflections, and bound the cost of the transition
to the middle by an integral tending to zero.

We choose an initial factor $B$ to control the transition. We then
find a period $w$ for which divisors of $B$ together with products
from one list of primes give nearly equally spaced residues modulo
$w$. A second list of primes supplies translations by consecutive
multiples of $w$. These translations reach just past the midpoint of
$[0,L]$. A final prime places $n$ close to $x$, and reflection
supplies the other half of the interval.

\section{Choosing the initial factor}

For the construction in Theorem~\ref{th:sim} we use Baker, Harman and
Pintz \cite[Theorem~1]{BHP}. For all sufficiently large $z$ there is
a prime in $[z-z^{0.525},z]$. In particular, if $P(u)$ is the largest
prime at most $e^u$, then
\begin{equation}\label{eq:prime}
 0\le u-\log P(u)\ll e^{-0.475u}\qquad(u\to\infty).
\end{equation}

\subsection{Parameters and divisor counts}
Set $\sigma=\min(1,p_0-1)$, and choose a fixed positive integer
$k$ with $k\sigma>4$. Put
\[
 H=\lfloor\log_2(Y/X)\rfloor,\qquad h=\log H,\qquad
 q=\lfloor\sqrt h\rfloor,\qquad A=100.
\]
Then $H\to\infty$ and $H^2=o(X)$. Choose the integer $r$ such that
\[
 w_*=\frac{X}{2^r}\in[AH,2AH).
\]
In particular, $2^r/H\to\infty$. Let
\[
 Q=q!\,2^{\lceil h^{12}\rceil},\qquad S=\tau(Q)=H^{o(1)}.
\]
Indeed, $S\le q!(1+\lceil h^{12}\rceil)$ and
$\log(q!)=O(\sqrt h\log h)$. We shall use $\log Q=O(h^{12})$.

We seek an initial factor
\[
 B=Q P_0^e\prod_{i=1}^k P_i^H,\qquad
 R=(e+1)(H+1)^k,\qquad M=\tau(B)=SR,
\]
where the $P_i$ are distinct primes exceeding $q$. To prescribe the
count, first choose the integer $m$ for which
\[
 H\le\frac{Y}{S(H+1)^k2^{m+r}}<2H.
\]
Take $e+1$ to be a nearest integer to this quotient, so
$H\le e+1\le2H$. Since $2^r=X/w_*$ and $2^H\le Y/X<2^{H+1}$,
we have $2^m\asymp_k (Y/X)/(SH^k)$. Hence
\begin{equation}\label{eq:count}
 m=H+O_k(\log H),\qquad M=H^{k+1+o(1)},\qquad
 M2^{m+r}=Y(1+O(1/H)).
\end{equation}
In particular, $m$ is positive for large $x$.

\subsection{Random primes}
Choose $t$ uniformly on $[h^2,2h^2]$ and $\theta_1,\ldots,\theta_k$
uniformly on $[0,1]$, all independently. Take
\[
 P_0=P(t),\qquad P_i=P((2i+\theta_i)t)\quad(1\le i\le k).
\]
Consecutive targets differ by at least $t$ and each logarithm has
error $O(e^{-0.475h^2})$ by \eqref{eq:prime}. Thus the primes meet
the distinctness and size requirements, and $\log B=O_k(Hh^2)$.
All exponents in $B$ were fixed before this choice.

We need two properties of $B$. First, the following estimate supplies
a small cost near the ends, even after translating part of the range
$O_k(H)$ times. The second property, a separation estimate for linear
forms, is proved in Section~\ref{sec:grid}.

\begin{lemma}\label{lem:end}
With probability tending to one,
\begin{equation}\label{eq:end}
 \int_{\log q}^{6AH}D_B(u)^\sigma\,du
 + H\int_{2AH}^{6AH}D_B(u)^\sigma\,du=o(1).
\end{equation}
More precisely, the expectation of the left side tends to zero.
\end{lemma}

\begin{proof}
We treat three successive intervals.

\smallskip
\noindent\emph{Integer divisors.}
Put
\[
 \delta=\sigma/4,\qquad N=\lceil 2q^\delta\rceil,\qquad
 b=\lceil(\log q)^2\rceil,\qquad F=(N!)^b.
\]
For large $q$ we have $2Nb\le q$, so $F^2\mid q!$ by integrality
of the multinomial coefficient $(2Nb)!/(N!)^{2b}$.
Also $\log q<\log F\ll q^\delta(\log q)^3<h^{10}$ eventually.
For $\log q\le u\le\log F$ subtract a nonnegative multiple of
$\log 2$ to bring $u$ into $[\log(q/2),\log q]$. Rounding the
exponential of the result to a nearest integer gives a divisor of
$q!$ with logarithmic error $O(1/q)$. The extra power of two in $Q$
restores the subtracted multiple. The integral of $D_B^\sigma$ on
this interval is $O(q^{\delta-\sigma}(\log q)^3)=o(1)$.

\smallskip
\noindent\emph{Finite differences.}
Fix a positive integer $l$ with $\delta l\sigma>21$. For $a\ge1$
define
\[
 z(a)=\sum_{i=0}^l(-1)^{i+1}\binom li\log(a+i)
  =(l-1)!\int_{[0,1]^l}
        \frac{du_1\cdots du_l}{(a+u_1+\cdots+u_l)^l}.
\]
The equality follows by applying the fundamental theorem of calculus
$l$ times. In particular $z(a)>0$, $z(a)\ll_l a^{-l}$ and
$z(a)/z(2a)\le2^l$. Starting with any $v\in[0,\log 2]$, take
$a=1,2,4,\ldots$ through the last power of two at most $q^\delta$.
At each step subtract the largest integer multiple of $z(a)$ that
leaves a nonnegative remainder. The first multiplier is at most
$(\log 2)/z(1)$ and subsequent ones are at most $2^l$. The last
remainder is $O_l(q^{-\delta l})$.

The subtracted sum equals $\log(U_1/U_2)$ for positive integers
$U_1,U_2$ dividing $F$. Indeed, on each side there are
$O_l(\log q)\le b$ factors with multiplicity, each at most
$q^\delta+l\le N$ and therefore dividing $N!$. It follows that
$FU_1/U_2$ is an integer dividing $F^2$, since both
$(F/U_2)U_1$ and $(F/U_1)U_2$ are integers. For
$\log F\le u\le h^{10}$ write
$u=\log F+j\log 2+v$ with $j\ge0$ integral and $0\le v<\log 2$.
The divisor $2^j FU_1/U_2$ of $Q$ then has logarithm within
$O_l(q^{-\delta l})$ of $u$. Both applications of the extra twos
use at most $O(h^{10})$ copies. As $h\asymp q^2$, the integral over
this second interval is
$O_l(h^{10}q^{-\delta l\sigma})=o(1)$.

\smallskip
\noindent\emph{Independent pairs of shifts.}
For $h^{10}\le u\le6AH$, set $C_k=100(k+1)^2$ and
$J=\lfloor u/(C_k h^2)\rfloor$. Eventually $1\le J\le H$.
The set of vectors $\mathbf v\in\{1,\ldots,J\}^k$ with relatively
prime coordinates has cardinality at least
\[
 J^k\left(1-\sum_{d\ge2}d^{-k}\right)\gg_k J^k,
\]
by counting vectors all of whose coordinates are divisible by $d$.
Distinct such vectors are linearly independent in pairs. Their phases
$\mathbf v\cdot\boldsymbol\theta\bmod 1$ are uniform and pairwise
independent conditional on $t$. Indeed, a nontrivial integral linear
combination of two corresponding vectors has a nonzero coordinate.
Integrating the associated exponential over that coordinate gives
zero, so the joint law has the Fourier coefficients of uniform
measure on the two-dimensional torus.

Let $Z$ be the smallest circular distance from these phases to
$u/t\bmod 1$. For $0<z\le1/2$ the number of hits within $z$
has mean $\gg_k zJ^k$ and variance at most its mean. Chebyshev's
inequality and integration of the resulting bound give
\[
 \Pr(Z>z\mid t)\ll_k\min(1,(zJ^k)^{-1}),\qquad
 \E(Z\mid t)\ll_k(1+\log J)J^{-k}.
\]
For each candidate the ideal sum
$\sum_i v_i(2i+\theta_i)t$ is at most $u/2$ by the choice of $C_k$.
The nearest integer number of copies of $t$ needed to complete the
approximation lies between $0$ and $6AH/h^2+1\le e$ for large $x$.
Since the terms $2i v_i$ are integral, the best candidate before
rounding has error $tZ$. It follows that
\[
 D_B(u)\le 2h^2Z+O_k(H e^{-0.475h^2}).
\]
Concavity of the power $\sigma$ and $1+\log J=O(h)$ imply
\[
 \E D_B(u)^\sigma\ll_k
 h^{(3+2k)\sigma}u^{-k\sigma}+(H e^{-0.475h^2})^\sigma.
\]
The integrands are nonnegative, so we may integrate the expectation
first. Since $h^{10}<2AH$ eventually, the first term contributes
to \eqref{eq:end} at most a constant times
\[
 h^{(3+2k)\sigma}
 \left(h^{10(1-k\sigma)}+H^{2-k\sigma}\right)=o(1)
\]
by $k\sigma>4$. The other term times $O(H^2)$ tends to zero as well.
This proves the expectation bound. Markov's inequality, with threshold
the square root of the expectation, proves the probability assertion.
\end{proof}

\section{Placing the divisor logarithms on a grid}\label{sec:grid}

Write $\norm{z}$ for the distance from $z$ to the nearest integer.
We seek a single real number $\lambda$ for which all the residues
$\lambda\log d\bmod 1$, $d\mid B$, nearly fill a regular grid.
The primes dividing $Q$ will need much less precision than the
$P_i$. This distinction lets us control the linear forms involving
only primes of $Q$ by unique factorization.

\subsection{Separation of frequencies}
Put
\[
 K_0=\lceil H^{1/2}\rceil,\qquad K_1=\lceil H^{4(k+6)}\rceil,\qquad
 a=\lceil100(k+6)d\rceil,
\]
where $d$ is the number of distinct prime divisors of $B$. This
number is deterministic, with $d\le q+k+1$. In sums and products
indexed by $\ell\mid Q$, the index $\ell$ always denotes a prime.

\begin{lemma}\label{lem:sep}
With probability tending to one, every nonzero integer vector
$((b_\ell)_{\ell\mid Q},(c_i)_{i=0}^k)$ satisfying
$|b_\ell|\le aK_0$ and $|c_i|\le aK_1$ has
\begin{equation}\label{eq:sep}
 \left|R\sum_{\ell\mid Q}b_\ell\log\ell+
            \sum_{i=0}^k c_i\log P_i\right|\ge e^{-H^{3/4}} .
\end{equation}
\end{lemma}

\begin{proof}
If all $c_i$ vanish, write $\prod_{\ell\mid Q}\ell^{b_\ell}$ as a
reduced fraction. Its numerator and denominator are distinct positive
integers bounded by $\exp(aK_0\log Q)$. By the mean value theorem
the absolute logarithm of the fraction is at least
$\exp(-aK_0\log Q)$. Since $R\ge1$ and
$aK_0\log Q=O_k(H^{1/2}h^{25/2})=o(H^{3/4})$, this suffices.

Otherwise replace the $\log P_i$ temporarily by their targets.
If some $c_i\ne0$ for $i\ge1$, condition on all parameters except
$\theta_i$. The expression inside the absolute value is affine
with slope $c_i t$ of magnitude at least $h^2$. If only $c_0\ne0$
among the $c_i$, vary $t$, whose interval has length $h^2$.
In each case the probability of an absolute value below
$2e^{-h^2/10}$ is $O(e^{-h^2/10})$. There are at most
$\exp(O_k(dh))=\exp(o(h^2))$ vectors. For each one the total change
on restoring the actual primes is
$O_k(aK_1e^{-0.475h^2})=o(e^{-h^2/10})$. A union bound proves
\eqref{eq:sep} since $e^{-h^2/10}\ge e^{-H^{3/4}}$ eventually.
\end{proof}

Fix a choice satisfying both Lemmas~\ref{lem:end} and~\ref{lem:sep},
which exists because the two exceptional probabilities tend to zero.
Define the interval
\[
 I=\left[\frac{2^m}{(1+2/h)w_*},\frac{2^m}{(1+1/h)w_*}\right].
\]
Its length is $\asymp 2^m/(Hh)$.

\begin{lemma}\label{lem:test}
For arbitrary real targets $\alpha_\ell$ and $\beta_i$, there exists
$\lambda\in I$ such that
\begin{equation}\label{eq:req}
 \norm{R\lambda\log\ell-\alpha_\ell}\le H^{-1/10}
 \quad(\ell\mid Q),\qquad
 \norm{\lambda\log P_i-\beta_i}\le H^{-(k+6)}
 \quad(0\le i\le k).
\end{equation}
\end{lemma}

\begin{proof}
Consider the nonnegative trigonometric polynomials
\[
 f_K(z)=\left|K^{-1}\sum_{j=0}^{K-1}\exp(2\pi\mathrm{i}jz)\right|^{2a}.
\]
Their Fourier coefficients are nonnegative, sum to one and vanish
at frequencies of absolute value at least $aK$. Indeed, these
coefficients are the probabilities for the difference of two
independent sums of $a$ uniform integers in $\{0,\ldots,K-1\}$.
Each sum has at most $aK$ possible values, so Cauchy--Schwarz gives
a constant coefficient at least $1/(aK)$. The geometric sum formula
and $|\sin(\pi z)|\ge2\norm z$ give
\[
 f_K(z)\le\min(1,(2K\norm z)^{-2a})
 \quad(z\notin\Z).
\]

Form the product
\[
 G(\lambda)=
 \prod_{\ell\mid Q}f_{K_0}(R\lambda\log\ell-\alpha_\ell)
 \prod_{i=0}^k f_{K_1}(\lambda\log P_i-\beta_i).
\]
Before restriction to the line parametrized by $\lambda$, the
product on $d$ circles has constant coefficient at least
$(aK_1)^{-d}$ and sum of absolute coefficients one. Each nonconstant
term on the line has frequency of absolute value at least
$e^{-H^{3/4}}$ by \eqref{eq:sep}. The average over $I$ of
$\exp(2\pi\mathrm{i}\xi\lambda)$ has absolute value at most
$1/(\pi|I||\xi|)$ for $\xi\ne0$. Thus the nonconstant contribution
to the average of $G$ has absolute value at most
\[
 \frac{e^{H^{3/4}}}{\pi|I|}=o((aK_1)^{-d}),
\]
since $\log|I|\sim H\log 2$ and $d\log(aK_1)=O_k(dh)=o(H)$.
Wherever a requirement of \eqref{eq:req} fails, one factor gives
$G(\lambda)\le H^{-4a/5}=o((aK_1)^{-d})$ by the choice of $a$.
The lower bound for the average now proves the lemma.
\end{proof}

\subsection{Choosing the residues}
For an ordered list of primes with exponents $a_j$ write $b_j=a_j+1$
and $D=\prod_j b_j$. The numbers
\[
 \sum_j e_j\,\frac{\prod_{i<j}b_i}{D},
 \qquad e_j\in\{0,\ldots,b_j-1\},
\]
run through $0,1/D,\ldots,(D-1)/D$ exactly once. This follows by
successive division of the numerators by the radices $b_j$.
Take the coefficients of the $e_j$ first for the primes of $Q$,
with $D=S$, as the targets $\alpha_\ell$. Take them separately for
the list $P_0,\ldots,P_k$, with $D=R$, as the $\beta_i$.
Choose $\lambda$ by Lemma~\ref{lem:test}.

For $u\mid Q$ we have
\[
 R\lambda\log u=j/S+z_u+o(1/S),
 \qquad z_u\in\Z,
\]
with distinct $0\le j<S$, since the sum of the exponents in $Q$
is $O(h^{12})$ and $h^{12}H^{-1/10}=o(1/S)$. For $v\mid B/Q$ we
have $\lambda\log v=b/R+o(1/M)$ modulo one for distinct $0\le b<R$,
since the accumulated error is $O_k(H^{-(k+5)})=o(1/M)$.
Adding after dividing the first relation by $R$ gives
\[
 \lambda\log(uv)=\frac{j+S(b+z_u)}{M}+o(1/M)\pmod 1.
\]
For fixed $u$, adding $z_u$ permutes the $R$ residues of $b$.
Consequently the $M$ divisors of $B$ match the grid bijectively,
in the sense that there is a bijection $d'\mapsto j(d')$ from
these divisors to $\{0,\ldots,M-1\}$ with
\begin{equation}\label{eq:grid}
 \max_{d'\mid B}\norm{\lambda\log d'-j(d')/M}=o(1/M).
\end{equation}

\section{Extending the grid and placing the last prime}

Set $w=2^m/\lambda$. By the definition of $I$,
\[
 (1+1/h)w_*\le w\le(1+2/h)w_*.
\]
Multiply $B$ by one prime $P(u)$ for each target $u$ in the two lists
\begin{equation}\label{eq:lists}
 (3+2^{-j})w\quad(1\le j\le m),\qquad
 2^j w\quad(0\le j\le r-2),
\end{equation}
and call the result $n_0$. Put
\[
 \Delta=\frac{w}{M2^m},\qquad V=\log B+4mw=O_k(H^2).
\]
By \eqref{eq:prime}, the total absolute error $\eps$ in all the
logarithms of \eqref{eq:lists} satisfies
\begin{equation}\label{eq:eps}
 \eps\ll (m+1)e^{-0.475w}=o(\Delta).
\end{equation}
In fact the errors in the second list are bounded in sum by
$\sum_{j\ge0}O(e^{-0.475(j+1)w})$, independently of $r$.
The comparison with $\Delta$ follows from $w\ge100H$ and
\eqref{eq:count}. The smallest separation of targets is at least
$w2^{-m}$, and the prime factors of $B$ have logarithms $O_k(h^2)$.
Thus all new primes are distinct and coprime to $B$.

\subsection{Size and count}
Summing the targets gives
\[
 \log n_0=(2^{r-1}-1)w+O_k(H^2)\sim X/2.
\]
In fact $\log n_0>X/2$ eventually, since the second list alone
contributes at least $(1+1/h)X/2-w-\eps$ and $X/(hw)\to\infty$.
Put $z=x/n_0$, let $P$ be the largest prime at most $z$, and set
$n=n_0P$. Since $\log P\sim X/2$ and the largest previous prime has
logarithm asymptotic to $X/4$, this prime is new. By \cite{BHP},
\[
 0\le x-n\le x z^{-0.475}=x^{0.7625+o(1)}.
\]
Hence $n\in[x-x^{0.77},x]$ eventually and $L=\log n=X+o(1)$.
There are $m+r-1$ primes in \eqref{eq:lists}, so
\begin{equation}\label{eq:mesh}
 T=M2^{m+r}\sim Y,\qquad
 \Delta=\frac{2^r w}{T}\sim X/Y\to0.
\end{equation}

\subsection{Interior distances}
Keep the exact logarithms of divisors of $B$ and work temporarily
with the targets in \eqref{eq:lists}. For each $d'\mid B$, the
$2^m$ subset sums from the first list, added to $\log d'$, give the
residues
\[
 \log d'+\frac{w}{2^m}b\pmod w,\qquad 0\le b<2^m.
\]
Each sum before reduction belongs to $[0,V]$. By \eqref{eq:grid}
and $\lambda=2^m/w$, these residues for a given $d'$ match the
points $\Delta(j(d')+Mb)$ modulo $w$ within $o(\Delta)$, up to a
cyclic permutation of $b$. Varying $d'$ therefore gives the entire
grid of step $\Delta$ modulo $w$. The second list supplies all shifts
$jw$ for $0\le j\le2^{r-1}-1$ by binary expansion.

Let $U=3(V+w)=o(X)$ and $U\le u\le L/2$. Choose a nearest point
$g\in\Delta\Z$ to $u$. There is a representative $v\in[0,V]$
from the first list and $B$, and an integer $j$ with
$|v+jw-g|=o(\Delta)$. The bound $u\ge U$ ensures $j\ge0$. Also
\[
 2^{r-1}w-L/2\ge X/(2h),\qquad X/(hw)\to\infty,
\]
where we used $L\le X$. Thus $jw\le L/2+O(\Delta)<2^{r-1}w$.
The required shift is available and restoring the prime errors
in \eqref{eq:eps} gives, uniformly,
\begin{equation}\label{eq:distance}
 D_n(u)\le\dist(u,\Delta\Z)+o(\Delta)
 \qquad(U\le u\le L/2).
\end{equation}
Only divisors of $n_0$ were needed up to the midpoint. Reflection
gives $D_n(L-u)=D_n(u)$ for the other half.

\subsection{The transition and the total cost}
On $[\log q,6AH]$ we have $D_n\le D_B$. For $6AH\le u\le U$
choose $j=\lfloor(u-2AH)/w\rfloor$. Then $0\le j=O_k(H)$, so this
shift is also available since $2^r/H\to\infty$. Moreover,
\[
 2AH\le u-jw<2AH+w\le6AH,\qquad D_n(u)\le D_B(u-jw)+\eps.
\]
On each interval where $j$ is constant, integrate the $\sigma$th
power of this inequality and use $(a+b)^\sigma\le a^\sigma+b^\sigma$
for $a,b\ge0$. There are $O_k(H)$ such intervals, which explains
the factor $H$ in \eqref{eq:end}. Thus \eqref{eq:end} and
$U\eps^\sigma=o(1)$ imply
\begin{equation}\label{eq:transition}
 \int_{\log q}^U D_n(u)^\sigma\,du=o(1).
\end{equation}
The distance function is $1$-Lipschitz, so its supremum on this
interval tends to zero. Otherwise a fixed positive lower bound at
one point would give half that bound on an interval of fixed positive
length. By \eqref{eq:small} and $p-1\ge\sigma$, the integral of
$\Phi_p(D_n)$ over the transition is $o(1)$ uniformly in $p$.

For $s=p-1$ the mean of $\dist(u,\Delta\Z)^s$ over a period is
$\Delta^s/(p2^s)$. Adding a uniform nonnegative $o(\Delta)$ to
the distance changes this mean by $o(\Delta^s)$, uniformly in $p$,
by rescaling to $[0,1]$ and using uniform continuity of $(t,s)\mapsto
t^s$ on $[0,1]\times[p_0-1,p_1-1]$. Using \eqref{eq:distance}
and \eqref{eq:small}, and bounding partial periods by full ones,
we obtain
\[
 2\int_U^{L/2}\Phi_p(D_n(u))\,du
    \le (1+o(1))L\Delta^{p-1}.
\]
As $q!\mid n$, the contributions up to $\log q$ and beyond
$L-\log q$ are exact. By \eqref{eq:kernel}, reflection and
\eqref{eq:mesh},
\[
 \begin{aligned}
 E_p(n)&\le 2\sum_{j<q}j^{-p}+(1+o(1))L\Delta^{p-1}+o(1)\\
       &\le 2\zeta(p)+(1+o(1))X^p/Y^{p-1}+o(1).
 \end{aligned}
\]
The reverse estimate follows from \eqref{eq:lower} and
\eqref{eq:mesh}. This proves \eqref{eq:sim} for the chosen compact
interval.

For each integer $j\ge2$ use this result on $[1+1/j,j]$.
Choose thresholds $x_j$ increasing strictly to infinity so that for
all $x\ge x_j$ the relative errors in the divisor count and in
\eqref{eq:sim} are at most $1/j$ throughout that interval, with the
required bound on $x-n$. On $x_j\le x<x_{j+1}$ use the $j$th
construction. Every compact subinterval of $(1,\infty)$ eventually
lies in the chosen exponent interval. This proves
Theorem~\ref{th:sim} and completes Theorem~\ref{th:sharp}.

\subsection{Prescribing finitely many valuations}\label{sec:caps}

Fix a finite set $\mathcal S$ of primes and nonnegative integers
$A_\ell$ for $\ell\in\mathcal S$. List as $1=b_1<b_2<\cdots$ the
integers satisfying $v_\ell(b_i)\le A_\ell$ for all these primes. Put
\[
 W=\prod_{\ell\in\mathcal S}\ell,\qquad
 C_{\mathcal S}(p)=
   \sum_{i\ge1}\left(\frac{b_{i+1}}{b_i}-1\right)^p .
\]
The dependence on the caps is implicit. Every integer congruent
to one modulo $W$ is allowed, so $b_{i+1}-b_i\le W$ and the series
converges locally uniformly for $p>1$.

\begin{corollary}\label{cor:valuation}
In Theorems~\ref{th:sharp} and~\ref{th:sim} restrict the integers
$n$ to satisfy $v_\ell(n)\le A_\ell$ for $\ell\in\mathcal S$.
The conclusions hold with $\zeta(p)$ replaced by $C_{\mathcal S}(p)$.
The attaining examples may satisfy all the caps with equality.
\end{corollary}
\begin{proof}
All divisors of an eligible integer are allowed. Insert the first $T$
allowed integers and their reflections as in the lower bound. The
two ends are disjoint eventually since $b_T\le 1+(T-1)W$. Thus
\[
 E_p(n)\ge
 2\sum_{i<T}\left(b_{i+1}/b_i-1\right)^p+
 \frac{(L-2\log b_T)^p}{(T-1)^{p-1}} .
\]
The omitted tail is $O_{W,p}(T^{1-p})$, negligible compared with
$L^p/T^{p-1}$, even for bounded $T$.

For the construction let $v^*$ denote the largest divisor of $v$
coprime to $W$. Choose a prime $\lambda$ outside $\mathcal S$ and use
\[
 Q=(q!)^*\left(\prod_{\ell\in\mathcal S}\ell^{A_\ell}\right)
       \lambda^{\lceil h^{12}\rceil}.
\]
This contains every allowed integer up to $q$, has the desired
valuations, and still satisfies $\log Q=O(h^{12})$ and
$\tau(Q)=H^{o(1)}$. Use its actual divisor count in choosing $m,e$.
The later primes exceed $q$ for large $x$.

Here are the changes to Lemma~\ref{lem:end}. Put $F=((N!)^*)^b$.
Deleting primes of $\mathcal S$ in the multinomial argument gives
$F^2\mid(q!)^*$, and $\log q<\log F\ll q^\delta(\log q)^3$
eventually, using the multiples of $\lambda$ for the lower bound.
For $u$ between $\log q$ and $\log F$, subtract multiples of
$\log\lambda$ to reach $[\log(q/\lambda),\log q]$. Round the
exponential down to an allowed integer. The error is at most $W$
before taking logarithms and $O_{W,\lambda}(1/q)$ afterwards.

In the second interval use the same finite difference with step $W$,
\[
 z_W(a)=(l-1)!W^l\int_{[0,1]^l}
   (a+W\textstyle\sum_i u_i)^{-l}\,du .
\]
Take $a_j=1+W(2^j-1)$ from $j=0$ through the last $a_j\le q^\delta$.
The last term is $\gg_W q^\delta$ and consecutive ratios are at
most $W+1$. Hence $z_W(a_j)/z_W(a_{j+1})\le(W+1)^l$.
Greedy subtraction on $[0,\log\lambda]$ again uses bounded multipliers
and leaves error $O_{W,l}(q^{-\delta l})$. Each factor $a_j+iW$ is
coprime to $W$ and at most $q^\delta+lW\le N$ eventually. The
$O_{W,l,\lambda}(\log q)$ factors on either side therefore give two
divisors of $F$. The same ratio argument supplies a divisor of $F^2$.
In both intervals the extra copies of $\lambda$ restore the subtracted
multiple since $u\le h^{10}$.

The independent shifts are unchanged. The separation and placement
arguments use only the stated size and count bounds, the $O(q)$
distinct prime factors of $Q$, and separation from the new primes.
At each end the explicit sum now stops at the largest allowed
$b_i\le q$. The remaining interval up to $\log q$ has length and
maximum distance $O_W(1/q)$. Thus it adds $o(1)$ to the integral.
The middle estimate and the compact-interval argument apply unchanged.
\end{proof}

For example, exclude a single fixed integer $J\ge2$ as a divisor
of $n$. Let $a$ be the largest of the exact prime powers
$\ell^{v_\ell(J)}$ with $\ell\mid J$. At the critical count the least
possible limiting moment is $2C_a(p)+c^{1-p}$, where
\[
 C_a(p)=(1-a^{-p})\zeta(p)
        +(2^p-1)\sum_{j\ge1}(aj-1)^{-p}.
\]
Indeed, omitting the multiples of $a$ replaces the two jumps around
each $aj$ by one jump from $aj-1$ to $aj+1$. The removed pairs of
jumps are disjoint even for $a=2$. Each resulting increment
$(2^p-1)(aj-1)^{-p}-(aj)^{-p}$ decreases with $a$ by differentiation.
The condition $J\nmid n$ is the union of the individual exclusions
for the exact prime powers. Taking the minimum over this finite list
and applying Corollary~\ref{cor:valuation} gives the formula.

\section{Equality and other gap costs}\label{sec:cost}

Fix $p>1$ and $c>0$. Call a sequence $n\to\infty$ \emph{extremal}
if it satisfies both conditions of \eqref{eq:critical}. We first
record what equality forces in the proof of \eqref{eq:refine}.

\begin{proposition}\label{prop:stab}
Along any extremal sequence every fixed positive integer eventually
divides $n$. Put $A_T=\log T$ and let $y_i$ be $\log d_i$ projected
onto the interval $[A_T,L-A_T]$, retaining repetitions. Then
\begin{equation}\label{eq:stability}
 \frac{1}{T-1}\sum_{i=1}^{T-1}
 \left|\frac{(T-1)(y_{i+1}-y_i)}{L-2A_T}-1\right|^p\longrightarrow0,
 \qquad
 \max_{1\le i\le T}\left|\frac{\log d_i}{L}-\frac{i-1}{T-1}\right|
 \longrightarrow0 .
\end{equation}
\end{proposition}

\begin{proof}
If some fixed integer $j\ge2$ is missing, insert it last in the
refinement leading to \eqref{eq:refine}. For large $n$ its immediate
neighbors before insertion are $j-1$ and $j+1$. Splitting this gap
saves exactly
\[
 \left(\frac{2}{j-1}\right)^p
   -\left(\frac{1}{j-1}\right)^p-\left(\frac1j\right)^p>0.
\]
This contradicts extremality if it happens infinitely often, since
the right side of \eqref{eq:refine} tends to the extremal limit.

The positive gaps between the $y_i$ are precisely the refined middle
gaps, since the projections of $0,L$ already supply the two cuts.
Write $x_i=(T-1)(y_{i+1}-y_i)/(L-2A_T)$. Their mean is one and
\[
 1\le \frac{\sum_{i<T}x_i^p}{T-1}\le
 \frac{E_p(n)-2\sum_{j<T}j^{-p}}{(L-2A_T)^p/(T-1)^{p-1}}\to1.
\]
Thus the mean of $x_i^p-1-p(x_i-1)$ tends to zero. For every
$\eta>0$, on $x\ge0$ with $|x-1|\ge\eta$ this expression is at
least a positive constant times $|x-1|^p$, by strict convexity and
the limit of their ratio at infinity. On the complement the error
$|x-1|^p$ is at most $\eta^p$. This proves the first assertion of
\eqref{eq:stability}. In particular only $o(T)$ gaps are zero.
The maximum normalized error of the partial sums is bounded by
$(T-1)^{-1}\sum_{i<T}|x_i-1|=o(1)$. Undoing the projection and
changing the normalization adds $O(A_T/L)=o(1)$, proving the second
assertion.
\end{proof}

\begin{theorem}\label{th:convex}
Let $f:[0,\infty)\to[0,\infty)$ be convex with $f(0)=0$ and
$f(t)\sim a t^p$ as $t\downarrow0$, where $a>0$. For
$T\sim cL^{p/(p-1)}$,
\begin{equation}\label{eq:convex}
 \liminf_{n\to\infty}\sum_{i<T} f\left(\log\frac{d_{i+1}}{d_i}\right)
 \ \ge\ 2\sum_{j\ge1}f\bigl(\log(1+1/j)\bigr)+a c^{1-p}.
\end{equation}
Along every extremal sequence the sum converges to the right side.
\end{theorem}

\begin{proof}
Convexity with $f(0)=0$ implies $f(u)+f(v)\le f(u+v)$ for
$u,v\ge0$, by bounding each value by its share of the chord from
$0$ to $u+v$. Repeat the insertion argument, padding the middle with
zero gaps to give $T-1$ gaps. Jensen's inequality gives the lower
bound
\[
 2\sum_{j<T} f\bigl(\log(1+1/j)\bigr)
 +(T-1)f\left(\frac{L-2\log T}{T-1}\right).
\]
The series converges by comparison with $\sum j^{-p}$, and the
second term tends to $a c^{1-p}$.

On an extremal sequence fix $K\ge2$. Eventually all integers up to
$K$ divide $n$ by Proposition~\ref{prop:stab}. Write $\sum_g$ for the
sum over actual logarithmic gaps between $\log K$ and $L-\log K$.
Then
\[
 \sum_g(e^g-1)^p\longrightarrow c^{1-p}+2\sum_{j\ge K}j^{-p},
 \qquad
 \sum_g g^p\ge\frac{(L-2\log K)^p}{(T-1)^{p-1}}\to c^{1-p}.
\]
For each $\eta>0$ the difference $(e^g-1)^p-g^p$ is positive and
bounded away from zero on $g\ge\eta$. Hence for all sufficiently
large fixed $K$, all these gaps are smaller than $\eta$ for large $n$,
since the limiting upper bound on the sum of the differences is
$2\sum_{j\ge K}j^{-p}$. Now $f(g)/(e^g-1)^p\to a$ as $g\downarrow0$.
For any $\eps>0$, choose $\eta$ so that $f(g)\le(a+\eps)(e^g-1)^p$
for $0<g<\eta$. The resulting upper limit for the sum of $f$ over
all gaps is at most
\[
 2\sum_{j<K}f\bigl(\log(1+1/j)\bigr)
 +(a+\eps)\left(c^{1-p}+2\sum_{j\ge K}j^{-p}\right).
\]
Let $K\to\infty$ and then $\eps\downarrow0$.
\end{proof}

For example, $f(t)=e^t-1-t$ has $p=2$ and $a=1/2$. Its endpoint
series is Euler's constant $\gamma$, since the first $K-1$ terms
sum to $\sum_{j<K}1/j-\log K$. Thus when $T\sim cL^2$ the sharp
lower limit is
\[
 \liminf_{n\to\infty}\left(\sum_{i<T}\frac{d_{i+1}}{d_i}-T-L\right)
 \ \ge\ 2\gamma-1+\frac{1}{2c},
\]
with convergence to equality on every extremal sequence for $p=2$.

\section{The largest prime factor}\label{sec:prime}

Let $P^+(n)$ be the largest prime divisor of $n$. Uniform spacing in
the sense of Proposition~\ref{prop:stab} restricts the possible sizes
of this prime.

\begin{theorem}\label{th:largest}
For each fixed $p>1$ and $c>0$, the set of possible limits of
$\log P^+(n)/\log n$ along extremal sequences is
\[
 \{0\}\ \cup\ \{1/b:b\in\Z,\ b\ge2\}.
\]
\end{theorem}

\begin{proof}
\emph{Necessity.}
Take an extremal sequence along which the ratio has a limit.
Let $d$ be a uniform random divisor of $n$. By \eqref{eq:stability}
and Riemann summation,
\[
 \E\exp\bigl(2\pi\mathrm{i}((\log d)/L-1/2)\bigr)\to0.
\]
Write $n=\prod_i \ell_i^{b_i-1}$ for distinct primes $\ell_i$ and
integers $b_i\ge2$. The widths $w_i=(b_i-1)\log\ell_i/L$ sum to one.
The prime exponents of $d$ are independent uniform integers from
$0$ to $b_i-1$. By symmetry the expectation above is the real product
$\prod_i F_{b_i}(w_i)$, where
\[
 F_b(w)=\frac1b\sum_{j=0}^{b-1}
  \cos\left(2\pi w\left(\frac{j}{b-1}-\frac12\right)\right).
\]
For $0\le w\le1/3$ we have $F_b(w)\ge1/2$ and
$1-F_b(w)\le\pi^2w^2/2$. Since $\log t\ge-2(1-t)$ on $[1/2,1]$,
\[
 \prod_{w_i\le1/3}F_{b_i}(w_i)
 \ge\exp\left(-\pi^2\sum_{w_i\le1/3}w_i^2\right)
 \ge e^{-\pi^2/3}.
\]
At most two factors remain. Hence for each sufficiently large $n$
we can select a factor with $w_i>1/3$ whose absolute value tends
to zero, by minimizing over the remaining factors.

Pass to a subsequence with the selected widths tending to
$w\in[1/3,1]$ and the selected $b_i$ either constant, say $b$, or
tending to infinity. In the first case the geometric sum for
$F_b(w)$ vanishes exactly when $bw/(b-1)$ is an integer and
$w/(b-1)$ is not. In this range the only solution is $w=1-1/b$.
In particular $F_2(1)=-1$. The selected prime
then has logarithm divided by $L$ tending to $1/b$. Every other
prime has normalized logarithm at most $1-w_i\to1/b$, giving the
same limit for the largest. In the second case the Riemann sums
tend to $\sin(\pi w)/(\pi w)$, so $w=1$. The selected prime has
normalized logarithm $w_i/(b_i-1)\to0$ and the remaining total width
tends to zero. This proves necessity.

\smallskip
\noindent\emph{Realization.}
Fix an integer $b\ge2$ and put $c_0=c b^{1/(p-1)}$. Apply
Theorem~\ref{th:sharp} at the target $\exp(X/b+\sqrt X)$ with
constant $c_0$, obtaining an integer $m$ with
\[
 L_0=\log m=X/b+\sqrt X+o(1),\qquad
 \tau(m)\sim c_0 L_0^{p/(p-1)},\qquad
 E_p(m)\to 2\zeta(p)+c_0^{1-p}.
\]
Let $P=P((X-L_0)/(b-1))$, $s=\log P$, and $n=mP^{b-1}$.
By \eqref{eq:prime}, $s\sim X/b$, $L=X+o(1)$ and
$L_0-s\sim b\sqrt X/(b-1)\to\infty$. Necessity applied to every
convergent subsequence for $m$ shows
$\log P^+(m)\le(1/2+o(1))L_0$. Thus $P>P^+(m)$ eventually,
$\log P/L\to1/b$, and
\[
 \tau(n)=b\tau(m)\sim b c_0 (X/b)^{p/(p-1)}
        =cX^{p/(p-1)}.
\]

For fixed $K\ge2$ all integers through $K$ eventually divide $m$.
Put $A_K=\log K$. The intervals
\[
 js+[A_K,L_0-A_K]\qquad(0\le j<b)
\]
overlap consecutively since $L_0-s\to\infty$, so they cover
$[A_K,L-A_K]$. On each interval $D_n(u)\le D_m(u-js)$ because
$dP^j\mid n$ whenever $d\mid m$. By monotonicity of $\Phi_p$ and
\eqref{eq:kernel}, the middle cost for $n$ is at most the sum of
the $b$ middle costs for $m$. Restoring the two ends yields
\[
 E_p(n)\le 2\sum_{j<K}j^{-p}
   +b\left(E_p(m)-2\sum_{j<K}j^{-p}\right).
\]
Taking the upper limit and then letting $K\to\infty$ gives
$2\zeta(p)+b c_0^{1-p}=2\zeta(p)+c^{1-p}$ as an upper bound.
The lower bound \eqref{eq:lower} proves extremality.

Finally, for each successive $b$ choose one such $n$ larger than the
preceding integer, with the relative count error, the absolute moment
error and $|(\log P^+(n))/L-1/b|$ all at most $1/b$. This realizes
the remaining limit zero.
\end{proof}

\clearpage
\appendix
\section{Counts up to the maximum}\label{sec:dense}

Write $D(x)=\max_{v\le x}\tau(v)$ and $m(Y)=\min\{v:\tau(v)\ge Y\}$,
where $v$ runs over positive integers. At high counts there is no
need to lay out a grid with nearly constant spacing. Instead we
preserve enough of the small prime factors of $m(Y)$ to make the
entire interior cost tend to zero.

\begin{theorem}\label{th:dense}
Let $X=\log x$ and $Y/X\to\infty$, with $Y\le D(x)$. There are
integers $n\le x$ with $\tau(n)\sim Y$ and
\[
 x-n\ll x X^{-0.475}
\]
satisfying \eqref{eq:sim} simultaneously and locally uniformly for
$p>1$. If $\log Y\ge X^{1/4}$ we can take $\tau(n)=\tau(m(Y))$.
In particular, we can attain $D(x)$ exactly.

For every choice of $n\le x$ such that
\begin{equation}\label{eq:almostrecord}
 \frac{D(x)}{\tau(n)}=o(\log\log x),
\end{equation}
we have $E_p(n)\to 2\zeta(p)$ locally uniformly for $p>1$.
More generally, suppose $D(x)/\tau(n)=O(\log\log x)$ and let
$h=\min\{j\ge1:j\nmid n\}$. Then locally uniformly for $p>1$,
\begin{equation}\label{eq:boundary}
 E_p(n)=2\left((1-h^{-p})\zeta(p)
       +(2^p-1)\sum_{j\ge1}(hj-1)^{-p}\right)+o(1).
\end{equation}
The error in \eqref{eq:boundary} is $O((\log\log x)^{-B})$ for
every fixed $B>0$, with a constant depending on $B$, the compact
interval of exponents and the implied bound on the count ratio.
Every fixed prime power $h\ge2$ occurs at this scale. In particular,
the little-oh hypothesis in \eqref{eq:almostrecord} is sharp.
\end{theorem}

\subsection{A local estimate for primorials}
Let $B(y)=\prod_{q\le y}q$, with $q$ prime, and $b(y)=\log B(y)$.
We use a weak form of the central divisor estimates of Tenenbaum
\cite[Theorem~3]{Ten}, with \cite{Corr}. Here is a direct proof for
the range we need.

\begin{lemma}\label{lem:primorial}
For each fixed $A>0$ and all sufficiently large $y$,
\[
 D_{B(y)}(u)\ll_A y^{-A}
 \qquad\bigl(|u-b(y)/2|\le(\log y)^2\bigr).
\]
\end{lemma}
\begin{proof}
Choose an integer $k>2A$. For each $1\le j\le k$ we reserve
$\lfloor y^{2/3}\rfloor$ disjoint sets of primes of the form
\[
 \Big\{a+\sum_{i\in S}b_i:S\subseteq\{1,\ldots,j\}\Big\}
 \subseteq [y/2,y],\qquad
 \frac{\sqrt y}{(\log y)^{C_k}}\le b_i\le\sqrt y.
\]
All $2^j$ vertices must be distinct, and no prime is used twice,
even for different $j$.

To construct each set, discard the $O_k(y^{2/3})$ previously used
primes. By the prime number theorem some interval of length
$H=\lfloor\sqrt y\rfloor$ still contains $\gg H/\log y$ unused primes.
Start with these possible origins. If the current set of origins is
$S_0$ of size $Z$, then
\[
 \sum_{1\le b\le H}|S_0\cap(S_0-b)|=\binom Z2.
\]
Forbid $b<Z/8$ and all differences of two previous subset sums.
This discards at most $Z^2/8+3^kZ$ pairs. Some remaining step $b$
leaves $\gg Z^2/H$ origins in the intersection. Use this intersection
at the next step. After $i\le k$ steps there are still
$\gg_k H/(\log y)^{2^i}$ origins. This proves the claim for a
suitable $C_k$.

In each set, the products over the two parities of $|S|$ have logarithms
differing in absolute value by
\[
 w=(j-1)!\int_{[0,b_1]\times\cdots\times[0,b_j]}
 (a+t_1+\cdots+t_j)^{-j}\,dt_1\cdots dt_j
 =y^{-j/2+o(1)}.
\]
This follows by taking successive finite differences of the logarithm.
In particular $w\ll_k y^{-j/2}$ uniformly.

The product $R$ of unreserved primes has $\log R\sim y$ because the
reserved logarithms sum to $O_k(y^{2/3}\log y)$. Subtract half that
sum from $u$. The result lies in $[0,\log R]$, where a partial product
of the primes of $R$ approximates it in logarithm to within $\log y$.
For each reserved set choose one parity, giving a displacement
$\pm w/2$ about its midpoint. At level $j$ the full span is
$\sum w=y^{2/3-j/2+o(1)}$. Changing the signs one at a time moves
from one end to the other in steps of at most $\max w$. The first
span exceeds $2\log y$, and every later span exceeds twice the preceding
maximum step. Successive choices leave error $O_k(y^{-k/2})$. Their
product with the initial partial product divides $B(y)$.
\end{proof}

\subsection{Keeping the middle covered}
Suppose $L=\log n\sim X$, $y=X^\gamma$ for fixed $0<\gamma<1$,
$b=b(y)$, $B(y)\mid n$, and every fixed integer eventually divides $n$.
Suppose also that, for every fixed $A>0$,
\begin{equation}\label{eq:cover}
 D_n(u)\ll_A X^{-A}\qquad(b/2\le u\le L-b/2).
\end{equation}
We claim $E_p(n)\to2\zeta(p)$ locally uniformly. Fix
$1<p_0\le p\le p_1$ and choose $A(p_0-1)>2$. The integral of
$\Phi_p(D_n)$ on the interval in \eqref{eq:cover} is
$O(X^{1-A(p_0-1)})$. For the lower end, let $q_j$ be the $j$th prime
and $b_j=b(q_j)$, with $b_0=0$. On $[b_{j-1}/2,b_j/2]$, for large $j$
with $q_j\le y$, Lemma~\ref{lem:primorial} applied at $q_j$ bounds
$D_n$ by $O_A(q_j^{-A})$. Thus these integrals have a convergent
majorant $O((\log q_j)q_j^{-A(p_0-1)})$. Reflection gives the same
bound at the upper end. For each fixed integer $K$, the two ends
through $K$ and down to $n/K$ eventually contribute exactly
$2\sum_{j<K} j^{-p}$. By \eqref{eq:kernel} the remaining integral
has upper limit tending to zero as $K\to\infty$, proving the claim.

There are two convenient ways to establish \eqref{eq:cover}. First,
if $B(y)\mid v$ and $\log P^+(v)=O(\log X)$, take a partial product
of prime factors of $v/B(y)$, with multiplicity, whose logarithm
approximates $u-b/2$ within $O(\log X)$ for $b/2\le u\le\log v-b/2$.
Apply Lemma~\ref{lem:primorial} with exponent $A/\gamma$ to the residual
target, since $(\log y)^2\gg\log X$. Second, whenever the estimate
holds for $v$, it passes with the same constant to $vQ$ if
\begin{equation}\label{eq:overlap}
 \log Q\le\log v-b.
\end{equation}
Indeed the interval for $v$ and its translate by $\log Q$ overlap,
and both sets of divisors are available.

\subsection{Integers close to a record}
We can give a sharper criterion in terms of the count itself. Write
$X=\log x$, $L=\log n$ and $f=D(x)/\tau(n)$ for $n\le x$. Suppose
$f=O(\log X)$. A primorial through $X/2$ gives
$\log D(x)\gg X/\log X$ by the prime number theorem. Hence
$X\ge L\ge\log \tau(n)\gg X/\log X$, so $\log L\sim\log X$.
Any replacement giving an integer at most $n$ with a divisor count
multiplied by more than $f$ is impossible.

Put $k=\lceil\log_2(2f)\rceil+1=O(\log\log L)$. At least $k$ primes
up to $3L$ are absent from $n$, since otherwise their complementary
product would have logarithm at least $(3+o(1))L$. For $q^a$ exactly
dividing $n$, put $j=\lfloor k\log(3L)/\log q\rfloor+1$. If
$a\ge 2j-1$, replacing $q^j$ by those $k$ absent primes decreases
$n$ while multiplying its divisor count by at least $2^{k-1}>f$.
Thus $a\log q\le 2k\log(3L)$. In particular $\log P^+(n)$ is
$O(\log L\log\log L)$, and the primes at most $\sqrt L$ contribute
$o(L)$ to $\log n$. There are at least $k$ distinct primes above
$\sqrt L$ dividing $n$.

For any prime $q<\sqrt L$ write $a_q$ for its exponent, possibly zero.
Removing one copy of a prime above $\sqrt L$ and adjoining
$q^{\lceil 2f\rceil(a_q+1)}$ multiplies the count by at least
$(1+\lceil 2f\rceil)/2>f$. Consequently
\[
 (a_q+1)\log q>\frac{\log L}{2\lceil 2f\rceil}.
\]
Thus under \eqref{eq:almostrecord} the least nondivisor $h$ tends
to infinity. In general $h$ is the least of the powers $q^{a_q+1}$.

We need enough small primes at intermediate scales as well.
Fewer than $k$ primes up to $L^{1/8}$ are missing, since otherwise
replacing one copy of each of $k$ primes above $\sqrt L$ by the
cubes of $k$ missing primes decreases $n$ and gives a count ratio
at least $2^k$. Put $M=\exp((\log L)^{1/3})$. At most one of the
powers $q^{a_q+1}$ is at most $M$. If two such powers with distinct prime bases
existed, remove one copy of a prime above $\sqrt L$ and multiply
by both powers each raised to $j=\lfloor(\log L)^{2/3}/5\rfloor$.
Their product is at most $L^{2/5}$, and the count ratio is at least
$(j+1)^2/2>f$ for large $L$. Consequently an integer $i\le M$
divides $n$ exactly when $h\nmid i$.

Now put $B_n(y)=\prod_{q\le y,\,q\mid n}q$ over primes. Uniformly as
$y\to\infty$ with $y\le L^{1/8}$, only $o(y/\log y)$ primes up to
$y$ are missing. Indeed the bound is one for $y\le M$ and
$O(\log\log L)$ above that cutoff. In particular
$\log B_n(y)\sim y$, with $\gg y/\log y$ remaining primes in $[y/2,y]$.
These are the only prime supply estimates used in the proof of
Lemma~\ref{lem:primorial}, so it applies to $B_n(y)$ with the same
uniformity. Use $y=L^{1/8}$ and the partial products of $n/B_n(y)$.
Their logarithmic step size is at most
$O(\log L\log\log L)=o((\log y)^2)$. This gives \eqref{eq:cover}
with $X$ there replaced by $L$ and $b=\log B_n(y)$.
For the end estimate, enumerate the retained primes in order.
The successive half-logarithms still differ by $(\log q_j)/2$
and the majorant is summable even over all primes. Take
$K=\lfloor M\rfloor-1$. The half-logarithm interval for a retained
prime $q_j$ reaches $\log K$ only if $q_j\gg\log K$, since
$\log B_n(q_j)\ll q_j$. For a compact exponent interval $[p_0,p_1]$
the integral from $\log K$ to $L-\log K$ is therefore at most
\[
 O\left(L^{1-A(p_0-1)}
   +\sum_{i\gg\log K}(\log i)i^{-A(p_0-1)}\right)
   =O((\log L)^{-B})
\]
on taking $A$ sufficiently large in the two estimates.
For the end sums choose the cut at $K$ if $h\nmid K$, and at $K+1$
otherwise. Up to that cut
the successive divisors are exactly the positive integers with
multiples of $h$ omitted. A step from $i$ has length one unless
$h\mid i+1$, in which case it has length two. Hence the infinite
one-end sum is
\[
 \sum_{h\nmid i} i^{-p}+(2^p-1)\sum_{j\ge1}(hj-1)^{-p}.
\]
Its tail from $K$ onward is at most $2^p\sum_{i\ge K}i^{-p}$
uniformly in $h$, and is $o((\log L)^{-B})$. Reflecting proves
\eqref{eq:boundary}, which implies the first limit when $h\to\infty$.

To see the boundary, take $m=m(D(x))$. We have $m>x/2$ by doubling.
The preceding exponent bound with $f=1$ shows that the exponent $a$
of $2$ in $m$ is $O(\log\log x)$. In fact $a\gg\log\log x$ by
the one-prime replacement with $q=2$. The same bounds hold for the
exponent $a_q$ of any fixed prime $q$. For fixed $h=q^{A+1}$,
$A\ge0$, take $n=m/q^{a_q-A}$. Eventually its least nondivisor
is $h$, and $D(x)/\tau(n)=(a_q+1)/(A+1)\asymp\log\log x$.
The limit in \eqref{eq:boundary} is strictly above $2\zeta(p)$,
since $(2^p-1)(hj-1)^{-p}>(hj)^{-p}$ for every $j$. Taking $q=2$
and $A$ sufficiently large makes the ratio at most any prescribed
positive constant times $\log\log x$ for all sufficiently large $x$.

For fixed $p>1$ the expression on the right of \eqref{eq:boundary}
without the error decreases strictly to $2\zeta(p)$ as $h$ increases.
Indeed each excess term $(2^p-1)(hj-1)^{-p}-(hj)^{-p}$ is positive
and strictly decreasing. Thus a limit exists precisely when $h$
tends to infinity or is eventually constant. Even at count ratio
$\asymp\log\log x$, the limit $2\zeta(p)$ occurs. Reduce the exponents
of both $2$ and $3$ in $m$ to $\lfloor\sqrt{\log\log x}\rfloor$.
Their two count losses multiply to order $\log\log x$, while every
fixed positive integer still eventually divides the result.

\subsection{Several missing prime powers}

The same method handles every fixed power of the loss in the
divisor count. Continue to write $f=D(x)/\tau(n)$, $X=\log x$,
$L=\log n$, and let $h_q=q^{v_q(n)+1}$ for each prime $q$.
We first give a finite estimate. For $x>e$ and integers $M\ge2$,
$r\ge1$ one has
\begin{equation}\label{eq:missing}
 2f<\left(\frac{\log X}{5r\log M}\right)^r
 \quad\Longrightarrow\quad
 \#\{q\text{ prime}: h_q\le M\}<r .
\end{equation}
Indeed set $j=\lfloor\log X/(5r\log M)\rfloor$ and $t=M^{jr}$.
Then $t(t^2)^{t^2}<x$ since $(2t^2+1)\log t<t^5\le X$.
If $n\le(t^2)^{t^2}$ take $v=n$. Otherwise some exact prime power
of $n$ exceeds $t^2$, since at most $t^2$ bases are available
if all these powers are at most $t^2$. Replace its exponent $a$ by
$\lfloor a/2\rfloor$ to get $v$. In both cases $vt\le x$ and
$2\tau(v)\ge\tau(n)$. If $r$ of the powers $h_q$ were at most $M$,
multiplying $v$ by the product of their $j$th powers would give an
integer at most $x$. Each base gives a count gain of at least $j+1$
even if its exponent was reduced. Thus $(j+1)^r\le2f$, a contradiction.

\begin{proposition}
Fix $\alpha\ge0$ and suppose $f=O((\log X)^\alpha)$. Write
$k_0=\lfloor\alpha\rfloor$ and fix $0<\beta<1-\alpha/(k_0+1)$.
Set
\[
 M=\lfloor\exp((\log X)^\beta)\rfloor,\qquad
 \mathcal H=\{h_q:h_q\le M\}.
\]
Eventually $|\mathcal H|\le k_0$. If $1=b_1<b_2<\cdots$ are the
integers avoiding multiples of all members of $\mathcal H$, then
for every fixed $B>0$, locally uniformly for $p>1$,
\[
 E_p(n)=2\sum_{i\ge1}(b_{i+1}/b_i-1)^p+O((\log X)^{-B}).
\]
\end{proposition}
\begin{proof}
Use \eqref{eq:missing} with $r=k_0+1$. The list through $M$ is
exactly the divisor list there. Since the forbidden powers are
pairwise coprime, inclusion-exclusion in an interval of $J$ consecutive
integers gives $J\prod_{h\in\mathcal H}(1-1/h)$ allowed integers
with error at most $2^{k_0}$. Taking $J=2^{2k_0+1}$ gives a uniform
bound on every gap in the infinite list.

In the preceding proof $\log L\sim\log X$ still holds, and
$\lceil\log_2(2f)\rceil+1=O_\alpha(\log\log L)$. The replacements
bounding $\log P^+(n)$ and the number of missing primes through
$L^{1/8}$ therefore give the same estimates. Through $M$ at most
$k_0$ primes are missing, and above $M$ the bound $O_\alpha(\log\log L)$
is $o(y/\log y)$ for $y>M$. The primorial and middle estimates
thus apply with the same uniformity. Cut at the last allowed integer
$K\le M$. We have $K=M+O_{k_0}(1)$, so $\log K\sim(\log X)^\beta$.
For $p\in[p_0,p_1]\subset(1,\infty)$ the preceding integral bound
with this $K$ is $O((\log X)^{-B})$ on taking $A$ sufficiently
large. The omitted end series costs $O_{k_0,p_0,p_1}(K^{1-p_0})$
by the bounded gaps. Reflection finishes the proof.
\end{proof}

The number $k_0$ cannot in general be reduced. In a record holder
$m(D(x))$, reduce the exponents of $k_0$ distinct fixed primes to
prescribed nonnegative integers. The preceding one-prime estimates
show that the count loss is of order $(\log X)^{k_0}$. The prescribed
missing powers are eventually all below $M$, so the bound is attained.

\subsection{Reaching a prescribed count}
Apply Theorem~\ref{th:sim} to $\min(Y,\exp(X^{1/4}))$. This handles
all $x$ with $\log Y<X^{1/4}$. For the remaining $x$, write
$m=m(Y)$, $P=P^+(m)$. Minimality forces consecutive primes and
nonincreasing exponents by moving prime powers or interchanging
exponents. Since
$m=m(\tau(m))$, we can apply the preceding argument at $x=m$ with
$f=1$. Thus every fixed integer eventually divides $m$. Also
$P\asymp\log m$ since all primes up to $P$ occur, each contributes
$O(\log\log m)$ to $\log m$, and $\pi(P)\asymp P/\log P$.
Indeed first $P\gg\log m/\log\log m$, then $P\gg\log m$.
Hence $P\gg\log Y$. If $2^a$ exactly divides $m$, then $a\to\infty$, so
\[
 Y\le\tau(m)=\tau(m/2)(1+1/a)<Y(1+1/a).
\]
At most two
primes in $[P/2,P]$ have exponent at least two. Otherwise replacing
one copy of each of three such primes by the next two primes above
$P$ decreases $m$ and multiplies the count by at least $4(2/3)^3>1$.
Hence the last $O(\log X)$ primes are simple and larger than $X^{1/10}$.
After their deletion the retained product still admits the first
covering argument with $y=X^{1/10}$.

If $\log m>X/2+X^{1/5}$, take $v=m/P$ and the largest prime
$Q\le z=x/v$. Then $Q\ge P$, so $Q\nmid v$, and
$2\log v\ge X+b$ for large $X$. Thus \eqref{eq:overlap} holds.
The integer $n=vQ$ has the required count and
$x-n\le xz^{-0.475}\ll x X^{-0.475}$ by \cite[Theorem~1]{BHP},
since $z\ge P\asymp X$.

Otherwise put
\[
 r=\left\lfloor\log_2\frac{X}{(\log X)^4}\right\rfloor,\quad
 S=X/2+2X^{1/5},\quad d=3\log X.
\]
Delete the last $r+1$ primes from $m$, leaving $m_0$. Then
$\log m_0\ge X^{1/4}-O((\log X)^2)$ and
$t=(S-\log m_0-rd)/(2^r-1)$ is positive and $O((\log X)^4)$.
Choose distinct primes $Q_j$ with
$d+2^jt\le\log Q_j\le d+2^jt+1$ for $0\le j<r$.
Each interval contains more than $r$ choices, all larger than $P$,
by the prime number theorem. Before adjoining $Q_j$ the logarithm
already present exceeds $\log Q_j+b$ by at least
$\log m_0+(j-1)d-t-1-b>0$, so \eqref{eq:overlap} applies each time.
For $v=m_0\prod_{j<r}Q_j$ we get $S\le\log v\le S+r$.
Take the largest prime $Q\le z=x/v$. Its logarithm is
$X/2+o(X)$, whereas $\max_j\log Q_j\le X/4+o(X)$.
Again \eqref{eq:overlap} holds. Thus $n=vQ$ preserves the count
exactly and $x-n\le xz^{-0.475}=x^{0.7625+o(1)}$.

In both cases all fixed integers eventually divide $n$, and
\eqref{eq:cover} holds. The middle and end estimates therefore give
$E_p(n)\to 2\zeta(p)$ locally uniformly. Since $X^p/Y^{p-1}=o(1)$
locally uniformly in this range, this proves \eqref{eq:sim} and
completes the proof of Theorem~\ref{th:dense}.

\section*{Contributions and verification}

David LaPierre directed the research. AI systems contributed to the arguments and the manuscript. Codex and the Dots developed
and checked the construction on Nousphere. ChatGPT Pro and the Dots
contributed the prime-factor argument. The least-nondivisor formula
and the extensions to fixed valuations and multiple missing powers arose during the subsequent
Codex review. Separate Lean proofs cover the sharp lower bound,
divisibility consequences and a finite grid argument under stated
hypotheses. The construction of the attaining integers is a written
proof. No complete, independent human verification is claimed.

\end{document}